\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=232mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{Complex Geometry of Integers}

\newcommand{\R}{\mathbb R}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\id}{\mathbf 1}
\newcommand{\K}{\mathbf K}
\newcommand{\E}{\mathbf E}
\newcommand{\dn}{\operatorname{dn}}
\newcommand{\ky}[1]{\lVert #1\rVert_{(k)}}

\newcommand{\ui}[1]{\vert\!\vert\!\vert #1\vert\!\vert\!\vert}
\newcommand{\lap}[2]{\mathcal P(#1,#2)}

\allowdisplaybreaks[1]
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\title[CGI 104. Ky Fan bounds for Sylvester equations]{CGI 104 --- A Two-by-Two Counterexample to Joci\'c's Means Conjecture and Sharp Ky Fan Bounds for Sylvester Equations}
\hypersetup{pdftitle={CGI 104 — A Two-by-Two Counterexample to Jocić’s Means Conjecture and Sharp Ky Fan Bounds for Sylvester Equations}}

\begin{document}

\begin{abstract}
A two-by-two example disproves Jocić’s proposed means inequality for normal operators. For every real $p\ge 2$, the optimal factor $C_{p,k}$ equals one for the operator norm and exceeds $1.0314$ for every Ky Fan sum of length $k\ge 2$. Its supremum over $k$ is $p/(2\pi)+O(1)$. We give a variational formula for a function $\Gamma$ such that $-6\le C_{p,k}-p\Gamma(k/p)\le C\sqrt p$ with an absolute constant $C$. The proof uses a sharp estimate for the Sylvester equation $HX+XK=Y$ with $H\ge aI>0$, $K\ge 0$ and $\|X\|\le 1$. If $Y$ has rank at most a positive integer $r$ and norm at most $aB$ for $B>1$, the supremum of the sum of the first $k$ singular values of $X$ is $LF(k/L)$ up to an error between $-r/4$ and $72r$, where $L=r\log B$ and $F$ is given by a hyperbolic secant series.
\end{abstract}

\maketitle
\section{Two extremal problems}\label{s:intro}

For two-by-two matrices over the Gaussian integers,
Jocić’s proposed bound is about $2815.57$. The largest singular
value is about $2736.70$, but the sum of the two singular values
is $2904$. The same bound appears twice because the matrix on
the right has rank one. In dimension $2000$ a geometric sequence
of eigenvalues makes the sum exceed the proposed bound by a factor
greater than $158.15$. We give both calculations below.

Let \(s_1(X)\ge s_2(X)\ge\cdots\) be the singular values of a
complex matrix, extended by zeros. Write
\(\ky{X}=\sum_{j=1}^k s_j(X)\), \(\|X\|=s_1(X)\), and use
\(\|X\|_1,\|X\|_2\) for the trace and Hilbert--Schmidt norms.
Throughout, \(k\) and the rank budget \(r\) are positive integers. We allow rectangular \(X\). The matrices acting on its left and
right can have different orders. All logarithms are natural, and
\(\log^+ y=\max(0,\log y)\) with \(\log^+0=0\).

\subsection{A sharp bound for a Sylvester equation}
Given a positive lower bound on \(H\), how large can the singular
values of a contraction \(X\) be if
\begin{equation}\label{eq:syl}
                  HX+XK=Y
\end{equation}
has a right side of low rank and bounded norm? We ask for the sum
of the first \(k\) singular values, allowing all the dimensions and
the spectra of \(H,K\) to vary. Define
\begin{equation}\label{eq:F}
 S_h=\sum_{n\in\mathbb Z}\sech(nh/2),\qquad
 F(x)=\frac{x}{S_{1/x}}\quad(x>0),\qquad F(0)=0 .
\end{equation}
The function \(F\) is increasing and strictly concave,
\(F'(0+)=1\), and \(F(\infty)=1/(2\pi)\). Put
\begin{equation}\label{eq:persp}
 \lap kL=L F(k/L)\quad (L>0),\qquad \lap k0=0.
\end{equation}

\begin{thm}\label{t:main}
Suppose \(H\ge aI\), \(K\ge0\), \(a>0\), \(\|X\|\le1\), and
\eqref{eq:syl} holds. Set
\[
 y_j=s_j(Y)/a,\qquad L=\sum_{j\le k}\log^+ y_j,\qquad
 R=\sum_{j\le k}\min(1,y_j^{1/4}).
\]
Then
\begin{equation}\label{eq:individual}
                  \ky X\le \lap kL+72R.
\end{equation}
If \(\rank Y\le r\) and \(\|Y\|\le aB\), \(B>1\), then the supremum
over all such problems satisfies
\begin{equation}\label{eq:sharp}
 \lap{k}{r\log B}-r/4\ \le\ \sup\ky X\
 \le\ \lap{k}{r\log B}+72r .
\end{equation}
The lower estimate holds with \(H=K\) and positive semidefinite
\(X,Y\).
\end{thm}

The constants in the remainders are convenient absolute bounds.
For \(k\) much smaller than \(r\log B\) the main term in
\eqref{eq:sharp} approaches \(k\) in relative size.
For the full trace norm, the supremum is
\[
                 \frac{r}{2\pi}\log B+O(r).
\]
The dependence on \(k\) between these two regimes will also
determine the constants in a power inequality.

\subsection{Powers inside a unitarily invariant norm}
Let \(A,B\) be normal matrices, \(p\ge2\) real, \(\theta=1/p\), and
put
\begin{equation}\label{eq:ab}
 D_0=AX+XB,\qquad H=|A|^p,\qquad K=|B|^p,\qquad
 Y=HX+XK.
\end{equation}
Here \(B\) denotes a matrix. For a unitarily invariant norm
\(\ui{\cdot}\), Joci\'c's means inequality
\cite[Theorem~4.1]{joc} and \cite{means} reads
\begin{equation}\label{eq:true}
       \ui{D_0}\le 2^{1-\theta}\ui{X}^{1-\theta}\ui{Y}^\theta.
\end{equation}
At the end of Section~4 of \cite[p.~33]{joc}, Joci\'c proposed
\begin{equation}\label{eq:proposal}
       \ui{D_0}\ \le\ 2^{1-\theta}\|X\|^{1-\theta}
                                \ui{|Y|^\theta}.
\end{equation}
For the operator norm the two formulas coincide. Their Ky Fan
versions differ already for \(2\times2\) positive definite matrices.

\begin{ex}\label{ex:two}
Set
\[
 A=B=\diag(1,64^{-\theta}),\qquad
 X=\begin{pmatrix}1/2&4/65\\4/65&1/8\end{pmatrix}.
\]
Then \(Y=uu^*\) with \(u=(1,1/16)^{\mathsf T}\). The leading
minors give \(0<2X<(49/48)I\). Since \(\|u\|^2=257/256<49/48\),
the right side of \eqref{eq:proposal} for the trace norm is at
most \(49/48\), whereas
\[
 \|D_0\|_1\ge\tr D_0=1+\tfrac14\,64^{-\theta}
                       \ge 33/32>49/48 .
\]
The same example works for every \(k\ge2\) by adjoining zero blocks.
The choice \(X+\varepsilon I\) with \(\varepsilon=2^{-10p}\)
even gives a positive definite \(Y\) in dimension two. Indeed the
same leading minors still give \(2(X+\varepsilon I)<(49/48)I\)
for \(\varepsilon\le2^{-20}\). The new right side matrix is
\(uu^*+2\varepsilon\diag(1,1/64)\), whose first singular value
is below \(49/48\) and whose second is at most \(2\varepsilon\).
The additional term in the bound for the trace norm is at most
\((49/48)2^{-9}<1/96\), less than the original gap.
\end{ex}

Write \(C_{p,k}\) for the least \(C\) such that
\begin{equation}\label{eq:C}
       \ky{AX+XB}\le
       C\,2^{1-\theta}\|X\|^{1-\theta}
                   \sum_{j\le k}s_j(Y)^\theta
\end{equation}
in all dimensions. Let \(C_p=\sup_{k\ge1} C_{p,k}\). By the
Ky Fan dominance principle, \(C_p\) is the least universal
multiplier for the right side of \eqref{eq:proposal}.
To describe the dependence on \(k\), put
\begin{equation}\label{eq:G}
 \Gamma(x)=
 \sup_{\substack{d\ge0\\\int_0^\infty d(s)\,\dd s\le x}}
                    \int_0^\infty \ee^{-s}F(d(s))\,\dd s ,
 \qquad x\ge0 ,
\end{equation}
where the supremum is over measurable functions. The optimizer
requires a single scalar parameter (Proposition~\ref{p:gamma}).

\begin{thm}\label{t:means}
For every \(p\ge2\) one has \(C_{p,1}=1\) and \(C_{p,k}>1.0314\)
for \(k\ge2\). With absolute implied constants,
\begin{align}
 C_{p,k}&\asymp\min(k,p),\qquad
 C_p=\frac{p}{2\pi}+O(1),\label{eq:go}\\
 -6\le C_{p,k}&-p\Gamma(k/p)\le C\sqrt p.\label{eq:profile}
\end{align}
Here \(C\) is an absolute constant, independent of \(p\) and \(k\).
As \(p\to\infty\), \(C_{p,k}/k\to1\) if \(k=o(p)\), and
\(C_{p,k}/p\to1/(2\pi)\) if \(k/p\to\infty\).
All lower estimates in these asymptotic assertions can be attained
to the stated precision with \(A=B>0,\ X>0,\ \rank Y=1\).
\end{thm}

Both theorems hold for bounded operators between Hilbert spaces
when \(s_j\) are approximation numbers. Section~\ref{s:final}
explains the passage from matrices. The estimates in
Theorem~\ref{t:means} concern the last display of \cite[p.~33]{joc}.
The question about signed powers at the beginning of that section
has a different right side.

\subsection{A Gaussian integer test and a uniform lower bound}\label{s:examples}
First let $p=2$.
Take $A=B=\operatorname{diag}(8,1)$ and
\[
 X=\mat{169}{32i}{-32i}{100},\quad
 D_0=\mat{2704}{288i}{-288i}{200},\quad
 Y=\mat{21632}{2080i}{-2080i}{200}.
\]
Here $i^2=-1$. Both $X$ and $D_0$ are positive definite, with determinants $15876$ and
$457856$. The matrix $Y=2uu^*$ for $u=(104,-10i)^T$ has rank one. Thus the proposed
right side is the same for both values of $k$. With
$x=\|X\|=(269+\sqrt{8857})/2$, its value is $b=\sqrt{2x\cdot21832}$.
\begin{center}
\begin{tabular}{clrr}
\hline
$k$& Quantity & Observed & Proposed bound\\
\hline
1& Largest singular value & $2736.6976\ldots$ & $2815.5733\ldots$\\
2& Sum of both singular values & $2904$ & $2815.5733\ldots$\\
\hline
\end{tabular}
\end{center}
The first observed value is $(2904+\sqrt{6601792})/2$. The second exceeds the
proposed bound by $3.1406\ldots\%$. Removing the phases by simultaneous
unitary conjugation also gives a real symmetric example.

\smallskip\noindent\textit{Varying the exponent.}
Keep $X$ fixed and put $A=B=\operatorname{diag}(64^\theta,1)$. Then $Y$
is unchanged. For $k\ge2$, the trace of $D_0$ gives the lower bound
\[
 C_{p,k}\ \ge\ R(\theta)=
 \frac{169+100\cdot64^{-\theta}}{x^{1-\theta}d^\theta},
 \qquad d=169+100/64.
\]
Indeed $\|Y\|=128d$. On $0<\theta\le1/2$,
\[
 (\log R)'=\log(x/d)-\frac{100\log64}{169\cdot64^\theta+100}
 <\frac{182}{170}-1-\frac{25}{363}\cdot4<0 .
\]
Here $x<182$, $d>170$ and $\log64>4$. Consequently
\[
 \boxed{C_{p,k}\ge R(1/2)=2904/b>1.0314\qquad(p\ge2,\ k\ge2).}
\]
Indeed, $94.111<\sqrt{8857}<94.112$ by squaring.
Thus $b^2<21832(269+94.112)<(2904/1.0314)^2$.

\subsection{A factor above 158 in dimension 2000}
\noindent Take $p=1000$, $k=2000$ and $b_j=16^{-j}$ for $0\le j<k$. Put
\[
 H=\operatorname{diag}(b_j),\qquad A=B=H^{1/p},\qquad
 X_{ij}=\frac{2\sqrt{b_i b_j}}{b_i+b_j}=\frac{2\cdot4^{|i-j|}}{16^{|i-j|}+1}.
\]
The Gram representation in \eqref{eq:cauchy} gives $X>0$. Also
$Y=HX+XH=2ff^*$ with $f_j=\sqrt{b_j}$, hence $\|Y\|<2\cdot16/15$.
The maximum row sum bounds the operator norm by
\[
 \|X\|\le1+4\sum_{n\ge1}\frac{4^{-n}}{1+16^{-n}}
 <1+\frac{16}{17}+\frac13=:S.
\]
As $S>16/15$, the proposed right side is below $2S$. On the other hand
$\ky{D_0}\ge\tr D_0=2\sum_{j<k}2^{-j/250}$. Therefore
\[
 C_{1000,2000}>
 \frac{255}{256S(1-\ee^{-\log(2)/250})}
 >\frac{255}{256S}\left(\frac{250}{0.6932}+\frac12\right)>158.15 .
\]
The middle step uses $\coth(t/2)>2/t$ for $t>0$ and
$\log 2<0.6932$, as the exponential series through degree seven
at $0.6932$ already exceeds two. The inequality is strict already for this finite matrix.

\subsection{Related bounds and method}
For normal coefficients with spectra in disjoint compact sets
\(E_0,F_0\), Beckermann and Townsend \cite[Theorem~2.1]{bt}
proved
\[
       s_{j+nr}(X)\le Z_n(E_0,F_0)\,s_j(X)
\]
when the displacement has rank at most \(r\).
Here the coefficients for \eqref{eq:syl} are \(H,-K\), and the
Zolotarev number is the infimum of
\(\max_{E_0}|f|/\min_{F_0}|f|\) over admissible rational functions
with numerator and denominator degrees at most \(n\).
Townsend and Wilber \cite{tw} used decay of the singular values
of \(Y\) to control individual singular values in high displacement
rank problems. In \eqref{eq:sharp} we prescribe the gap on one side
and the size of the displacement. We impose no upper spectral bound
on either coefficient. The objective is a partial sum, and the
dependence on its length is part of the assertion.
Related elliptic constants for a different objective arise in
low-rank approximation of matrix square-root updates \cite{elliptic}.
Two other questions in this series concern how much information
a single norm can convey. For positive coefficients and an operator
monotone function, the commutator estimate of \cite{comm} controls
all Ky Fan sums by applying the scalar function to the singular values
of the input. The plus sign and normal coefficients in \eqref{eq:proposal}
lead to the factor $C_{p,k}$ studied here. For Schatten Mazur maps,
\cite{mazur} finds a two-dimensional obstruction to the scalar
Lipschitz constant near the identity. In Section~\ref{s:examples}, keeping $p=2$ fixed
and changing the length of the singular value sum already reveals
a failure of the proposed bound.

We first compress a polar decomposition of \eqref{eq:syl} to the
leading right singular subspace of \(X\). This gives an equation
\(GD+DG=\Re C\) in which \(D\) has precisely the singular values
under consideration. Comparing \((t+D)G(t+D)\) and
\((t-D)G(t-D)\) bounds a sum of logarithms. An integrated
eigenvalue count controls the poles in this comparison. A family of
measures on \((0,1)\) turns the logarithms into upper bounds
for \(\sum_j(s_j(X)-u)_+\) at all levels \(u\).
The optimizing measure and the Cauchy matrices in the lower bound
give the same function \(F\) by two classical identities for elliptic
functions. Finally, splitting the spectra into geometric intervals
converts the allocation of \(k\) singular values in \eqref{eq:C}
into the integral in \eqref{eq:G}.

\section{An integrated determinant estimate}\label{s:det}

For \(t>0\) and \(d\ge0\), write
\[
             Q(t,d)=\log\left|\frac{t+d}{t-d}\right|.
\]
Values at isolated poles will be immaterial in integrals.
The following proposition is the upper estimate needed for every
choice of the integrating measure in Section~\ref{s:ell}.

\begin{prop}\label{p:int}
Under the hypotheses and notation of Theorem~\ref{t:main},
write \(d_j=s_j(X)\) for \(1\le j\le k\). For almost every
\(t\in(0,1)\) one has
\begin{equation}\label{eq:integrated}
 2\sum_{j\le k}Q(t,d_j)\le L+\mathcal E(t),\qquad
 \int_0^1\mathcal E(t)\frac{t\,\dd t}{\sqrt{1-t^2}}
                         \le 144\pi R ,
\end{equation}
where \(\mathcal E\) is nonnegative.
\end{prop}

\subsection{Compression and a weighted trace}
Divide \(H,K,Y\) by \(a\), so \(H\ge I\). We may enlarge the
spaces to a common dimension at least \(k\), adjoining zeros to
\(K,X,Y\) and an identity to \(H\). Write \(X=V|X|\) with
\(V\) unitary. Compress the three matrices
\[
       |X|,\qquad \tfrac12(V^*HV+K),\qquad V^*Y
\]
to a subspace spanned by \(k\) leading eigenvectors of \(|X|\).
Call the resulting matrices \(D,G,C\), respectively. The subspace
reduces \(|X|\), so taking the Hermitian part of \(V^*Y\) gives
\begin{equation}\label{eq:red}
 0\le D\le I,\quad G\ge\tfrac12 I,\quad GD+DG=\Re C,
 \qquad s_j(C)\le y_j\quad(1\le j\le k).
\end{equation}
In particular the eigenvalues of \(D\) are \(d_1,\ldots,d_k\).

\begin{lem}\label{l:energy}
Let \(w_j=\min(1,y_j^{1/4})\). In \eqref{eq:red},
\begin{equation}\label{eq:trace}
             \tr(G^{-1}D^2)\le16\sum_{j\le k}w_j=16R .
\end{equation}
\end{lem}

\begin{proof}
For \(s=2^{n-1}\), \(n=0,1,\ldots\), use a subscript \(s\) for
the compression to the spectral interval \([s,2s)\) of \(G\).
Writing \(G_s=3sI/2+T_s\), with \(\|T_s\|\le s/2\), gives
\[
 D_s=\frac{\Re C_s}{3s}+E_s,\qquad
 E_s=-\frac{T_sD_s+D_sT_s}{3s}.
\]
Thus \(\|E_s\|\le1/3\) and \(\|E_s\|_1\le\|D_s\|_1/3\).
Let \(m=\#\{j\le k:y_j\ge1\}\). The first term in this display
has norm at most \(4/3\). Its singular values after the first
\(2m\) have sum at most \(\sum_{m<j\le k}y_j/(3s)\).
Indeed, truncate \(C\) after \(m\) terms in a singular value
decomposition before taking the compression and the Hermitian
part. The truncated term has rank at most \(2m\), and the discarded
term has the stated trace norm bound. Hence
\[
                 \tr D_s\le4m+\frac{1}{2s}\sum_{m<j\le k}y_j .
\]
Use \(D^2\le D\), multiply by \(1/s\), and sum over the intervals.
Since \(\sum_s1/s=4\) and \(\sum_s1/(2s^2)=8/3\), this gives
\eqref{eq:trace}.
\end{proof}

\subsection{A resolvent count}
For a matrix \(Z\) write \(n_\lambda(Z)=\#\{j:s_j(Z)>\lambda\}\).
We use the finite-dimensional counting argument behind the
Birman--Schwinger principle. Its scalar form for the Cauchy
transform of a positive point measure is Boole's identity
\cite[Eq.~(1.5)]{psz}, up to normalization.

\begin{lem}\label{l:count}
For any Hermitian \(D\), any compatible matrix \(B_0\), and
\(\lambda>0\),
\begin{equation}\label{eq:weak}
 \int_{\R} n_\lambda\big(B_0^*(tI-D)^{-1}B_0\big)\,\dd t
                         =\frac{2}{\lambda}\|B_0\|_2^2 .
\end{equation}
\end{lem}

\begin{proof}
Let \(N_T(t)\) count the eigenvalues of \(T\) strictly above \(t\).
Compute the negative inertia of
\[
            \begin{pmatrix}tI-D&B_0\\B_0^*&\lambda I\end{pmatrix}
\]
by the two Schur complements. The number of eigenvalues of the
compressed resolvent strictly above \(\lambda\) equals
\(N_{D+B_0B_0^*/\lambda}(t)-N_D(t)\) off a finite set.
Changing \(D,t\) to \(-D,-t\) gives
\(N_D(t)-N_{D-B_0B_0^*/\lambda}(t)\) for those strictly below
\(-\lambda\). The integrals of the two differences are the
corresponding differences of traces.
\end{proof}

\subsection{Removing the poles}
Choose a unitary \(U\) whose columns are eigenvectors of \(\Re C\)
in decreasing eigenvalue order. The min--max principle gives
\(\lambda_j(\Re C)\le s_j(C)\), by testing the orthogonal
complement of the leading \(j-1\) right singular vectors of \(C\).
Consequently
\[
 \Re C\le U\diag(y_j)U^*,\qquad
 \diag(\sqrt{y_j})=\Psi W J ,
\]
where
\[
 \Psi=\diag(\sqrt{w_j}),\qquad W=\diag(w_j^{3/2}),\qquad
 J=\diag(\sqrt{\max(1,y_j)}).
\]
We suppress identity matrices next to scalar arguments of a
resolvent. Put
\begin{align*}
 A(t)&=tG^{-1/2}(t-D)^{-1}U\Psi=A_0+A_1(t),\\
 A_0&=G^{-1/2}U\Psi,\qquad
 A_1(t)=G^{-1/2}D(t-D)^{-1}U\Psi.
\end{align*}
By Lemma~\ref{l:energy}, \(B_0=[DG^{-1/2},\,U\Psi]\)
satisfies \(\|B_0\|_2^2\le17R\). The matrix \(A_1(t)\) is a
rectangular block of the resolvent in Lemma~\ref{l:count}, so
\begin{equation}\label{eq:acol}
           \int_0^1 n_\lambda(A_1(t))\,\dd t\le34R/\lambda.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{p:int}]
The determinant comparison begins with the identity
\[
 (t+D)G(t+D)=(t-D)G(t-D)+2t\Re C.
\]
For \(t>0\) outside the spectrum of \(D\), divide determinants
by \(\det((t-D)G(t-D))\). Monotonicity of the determinant on
positive matrices and \(\det(I+MN)=\det(I+NM)\) give
\begin{align}
 \exp\left(2\sum_{j\le k}Q(t,d_j)\right)
 &\le\det\big(I+(2/t)JW A(t)^*A(t)WJ\big) \notag\\
 &\le\ee^L\det\big(I+(2/t)W A(t)^*A(t) W\big).
                                                   \label{eq:ratio}
\end{align}
The second inequality uses \(\det J^2=\ee^L\) and \(J^{-2}\le I\).
The last determinant is bounded above by
\[
 \prod_{i=0,1}\det\big(I+(4/t)W A_i^*A_i W\big).
\]
Indeed \(A^*A\le2(A_0^*A_0+A_1^*A_1)\), and
\(\det(I+P+Q)\le\det(I+P)\det(I+Q)\) for \(P,Q\ge0\), by
factoring out \(I+P\) and using
\(Q^{1/2}(I+P)^{-1}Q^{1/2}\le Q\).

Take logarithms. Since \(G^{-1}\le2I\), the contribution of
\(A_0\) is bounded by
\(\sum_{j\le k}\log(1+8w_j^4/t)\).
Its integral against \(t(1-t^2)^{-1/2}\,\dd t\) is at most
\(4\pi R\). The contribution of \(A_1\) is at most
\begin{equation}\label{eq:alog}
              \sum_{j\le k}\log\big(1+4w_j^3s_j(A_1)^2/t\big).
\end{equation}
To see this, the product of the first \(\ell\) singular values
of \(A_1W\) is bounded by
\(\prod_{j\le\ell}s_j(A_1)w_j^{3/2}\), by taking the
\(\ell\)-th exterior power. Apply increasing convex comparison
to the logarithms with \(z\mapsto\log(1+4\ee^{2z}/t)\).
One can first take invertible factors and then pass to the limit.

Set \(\dd\nu(t)=\dd t/\sqrt{1-t^2}\) on \((0,1)\).
For a measurable subset \(E_0\) of this interval,
\(\nu(E_0)\le 2\sqrt{|E_0|}\), by moving it to the right endpoint.
By \eqref{eq:acol},
\[
       \nu\{s_j(A_1)>\lambda\}\le2\sqrt{\frac{34R}{j\lambda}}.
\]
Use \(t\log(1+b/t)\le\log(1+b)\) for \(0<t\le1\), \(b\ge0\).
Integrating the distribution function of \(s_j(A_1)\), with
\(v=2w_j^{3/2}\lambda\) for \(w_j>0\), now gives
\begin{align*}
 &\int_0^1 t\log(1+4w_j^3s_j(A_1)^2/t)\,\dd\nu(t)\\
 &\qquad\le 2\sqrt{34R/j}\,\sqrt2\,w_j^{3/4}
             \int_0^\infty\frac{2\sqrt v}{1+v^2}\,\dd v
   =4\pi\sqrt{34R/j}\,w_j^{3/4}.
\end{align*}
For \(w_j=0\) both sides vanish. Since \(w_j\le\min(1,R/j)\),
\[
 \sum_{j\le k}\sqrt{R/j}\,w_j^{3/4}
       \le R\int_0^\infty x^{-1/2}\min(1,x^{-3/4})\,\dd x=6R
\]
when \(R>0\). The case \(R=0\) gives \(D=0\) by
Lemma~\ref{l:energy}. We have proved \eqref{eq:integrated}, since
\(4\pi+24\pi\sqrt{34}<144\pi\).
\end{proof}

\section{The extremal curve for a Sylvester equation}\label{s:ell}

\subsection{A family of logarithmic potentials}
For \(0\le c\le1\) put \(c'=\sqrt{1-c^2}\) and
\begin{equation}\label{eq:uv}
 u(c)=\int_0^c\sqrt{\frac{c^2-t^2}{1-t^2}}\,\dd t,\qquad
 v(c)=\frac{u(c')}{2\pi}.
\end{equation}
Thus \(u(0)=0\) and \(u(1)=1\). On \((0,1)\) define
\begin{equation}\label{eq:density}
 \dd\sigma_c(t)=\frac1\pi\sqrt{\frac{(t^2-c^2)_+}{1-t^2}}\,\dd t .
\end{equation}

\begin{lem}\label{l:potential}
The measure \(\sigma_c\) has mass \(2v(c)\). For \(0\le d\le1\),
\begin{equation}\label{eq:potential}
     \int_0^1 Q(t,d)\,\dd\sigma_c(t)\ \ge\ (d-u(c))_+ ,
\end{equation}
with equality for \(c\le d\le1\).
\end{lem}

\begin{proof}
The substitution \(s=\sqrt{1-t^2}\) gives the mass. Write
\(P(d)\) for the integral. We may take \(0\le c<1\).
The logarithms are integrable, with a continuous integral for
\(0\le d\le1\). For instance the densities are bounded in
\(L^{3/2}(0,1)\), and translations of the logarithm are
continuous locally in \(L^3\).
Differentiation away from \(0,c,1\), followed by \(x=t^2\),
gives
\[
 P'(d)=\frac1\pi\,\operatorname{pv}\int_{c^2}^1
       \frac{x-c^2}{x-d^2}\,
       \frac{\dd x}{\sqrt{(x-c^2)(1-x)}} .
\]
At an interior pole, subtracting the value of the density at
the pole on a small symmetric interval gives the principal value
formula. The integral of \(1/(x-d^2)\) against the normalized
arcsine density in this formula is
\[
 \begin{cases}
 \big((c^2-d^2)(1-d^2)\big)^{-1/2},&0<d<c,\\
 0,&c<d<1 .
 \end{cases}
\]
Indeed, \(x=(c^2+z^2)/(1+z^2)\) reduces the integral to
\((2/\pi)\int_0^\infty (c^2-d^2+(1-d^2)z^2)^{-1}\dd z\),
whose principal value in the second case is zero. It follows
that
\[
              P(d)=d-\int_0^{\min(c,d)}
                          \sqrt{\frac{c^2-t^2}{1-t^2}}\,\dd t
\]
since \(P(0)=0\). This proves \eqref{eq:potential}.
\end{proof}

Integrate Proposition~\ref{p:int} against \(\sigma_c\), using
\(\sigma_c\le\sigma_0\) for the error. This gives the useful
estimate
\begin{equation}\label{eq:threshold}
        \sum_{j\le k}(s_j(X)-u(c))_+\le v(c)L+72R.
\end{equation}
Adding \(ku(c)\) gives an upper bound for \(\ky X\).
It remains to evaluate the minimum.

\subsection{Two formulas for the same curve}
We use the modulus convention for complete elliptic integrals,
\[
 \K(c)=\int_0^{\pi/2}\frac{\dd t}{\sqrt{1-c^2\sin^2 t}},
 \qquad
 \E(c)=\int_0^{\pi/2}\sqrt{1-c^2\sin^2 t}\,\dd t.
\]

\begin{lem}\label{l:curves}
For \(x\ge0\) the function in \eqref{eq:F} satisfies
\begin{equation}\label{eq:leg}
       F(x)=\min_{0\le c\le1}\big(xu(c)+v(c)\big).
\end{equation}
For \(x>0\) the minimizer is the unique \(c\in(0,1)\) with
\begin{equation}\label{eq:x}
       x=\frac{\K(c')}{2\pi\K(c)}.
\end{equation}
At this value, \(F(x)=1/(4\K(c))\) and \(F'(x)=u(c)\).
\end{lem}

\begin{proof}
Substitution in \eqref{eq:uv} and differentiation give
\[
 u(c)=\E(c)-(1-c^2)\K(c),\qquad
 u'(c)=c\K(c),\qquad v'(c)=-\frac{c}{2\pi}\K(c').
\]
The right side of \eqref{eq:x} decreases from infinity to zero.
This proves the assertion about the minimum for \(x>0\).
Legendre's relation \cite[Eq.~19.7.1]{dlmf} is
\[
       \E(c)\K(c')+\E(c')\K(c)-\K(c)\K(c')=\pi/2 .
\]
Substituting \eqref{eq:x} gives \(xu(c)+v(c)=1/(4\K(c))\).

To obtain the lattice sum in \eqref{eq:F}, evaluate the Fourier
series for the Jacobi elliptic function \(\dn\) at zero, with
modulus \(c'\). The nome is \(q=\exp(-\pi\K(c)/\K(c'))\) and
\(\dn(0,c')=1\). By \cite[Eqs.~22.2.1 and 22.11.3]{dlmf},
\[
 \frac{2\K(c')}{\pi}
     =1+4\sum_{n\ge1}\frac{q^n}{1+q^{2n}}
     =1+2\sum_{n\ge1}\sech\big(n/(2x)\big)=S_{1/x}.
\]
Thus \(x/S_{1/x}=1/(4\K(c))\). Differentiation at the
minimizer gives \(F'(x)=u(c)\). At \(x=0\) the minimum is zero.
\end{proof}

It follows that \(F\) has the monotonicity, strict concavity
and limiting values stated after \eqref{eq:F}.
In particular
\begin{equation}\label{eq:inf}
 \lap kL=\min_{0\le c\le1}\{ku(c)+Lv(c)\}
\end{equation}
is increasing in each argument, with Lipschitz constants \(1\)
in \(k\) and \(1/(2\pi)\) in \(L\). Equations
\eqref{eq:threshold} and \eqref{eq:inf} prove
\eqref{eq:individual}. For the upper bound in
\eqref{eq:sharp} use \(L\le r\log B\) and \(R\le r\).

\subsection{Positive matrices on a geometric grid}
For distinct positive \(b_i\) the matrix
\begin{equation}\label{eq:cauchy}
 T_{ij}=\frac{2\sqrt{b_i b_j}}{b_i+b_j}
       =\sech\left(\frac{\log b_i-\log b_j}{2}\right)
\end{equation}
is the Gram matrix of the linearly independent functions
\(\sqrt{2b_i}\ee^{-b_i t}\) in \(L^2(0,\infty)\). For
\(H=K=\diag(b_i)\), the matrix \(HT+TH\) has rank one.
If the logarithms are equally spaced by \(h>0\), the row sums
give \(\|T\|\le S_h\). The integral of \(\sech(t/2)\) over
\(t\ge0\) is \(\pi\), so left and right Riemann sums give
\begin{equation}\label{eq:riemann}
           \max(1,\pi/h)\le S_h\le 1+2\pi/h.
\end{equation}

\begin{proof}[Lower bound in Theorem~\ref{t:main}]
Write \(k=rq+m\) with \(0\le m<r\), and set \(t=m/r\),
\(\ell=\log(1+\pi B)\). We prove the sharper estimate
\[
 \sup\ky X\ge \lap{k}{r\ell}-rt(1-t).
\]
Take \(r-m\) blocks of order \(q\) and \(m\) of order \(q+1\).
When \(q=0\) only the \(m=k\) nonempty blocks are used.
For each positive block size \(n\) choose \(h=\ell/n\),
\(b_j=a\ee^{jh}\), \(0\le j<n\), and \(H=K=\diag(b_j)\).
The block \(X=T/S_h\) is a positive contraction and its displacement
is positive of rank one. Since \(1/(hS_h)=F(1/h)\le1/(2\pi)\),
\[
 \frac{\|Y\|}{a}=\frac{2(\ee^\ell-1)}{S_h(\ee^h-1)}
             \le \frac{2\pi B}{hS_h}\le B .
\]
The direct sum has order \(k\) and displacement rank at most \(r\).
With \(P(s)=\lap s\ell\), each block contributes \(n/S_h=P(n)\)
to the trace. By concavity, \(F(0)=0\) and \(0\le F'\le1\),
the perspective is nondecreasing in each argument and is
\(1\)-Lipschitz in its first argument. In particular
\[
 P(q+t)-(1-t)P(q)-tP(q+1)
 \le(1-t)\big(P(q+t)-P(q)\big)\le t(1-t).
\]
Multiply by \(r\). Since \(rP(q+t)=\lap{k}{r\ell}\ge\lap{k}{r\log B}\)
and \(t(1-t)\le1/4\), this proves the stated bounds.
\end{proof}

\section{Power bounds and the two limiting regimes}\label{s:powers}

We work first with matrices. Unless indicated otherwise,
\(H,K\ge0\), \(Y=HX+XK\), and
\begin{equation}\label{eq:q}
   \theta=1/p,\quad y_j=s_j(Y),\qquad
                   Q_k=\sum_{j\le k} y_j^\theta .
\end{equation}
By homogeneity we may take \(\|X\|=1\) for nonzero \(X\).
For \eqref{eq:ab}, normality gives
\begin{equation}\label{eq:polar}
              \ky{D_0}\le\ky{H^\theta X}+\ky{XK^\theta},
\end{equation}
since the polar factors of \(A,B\) can be taken unitary and
commute with the corresponding absolute values.

\subsection{The first singular value}
We give a proof of the operator norm case of \eqref{eq:true}.
For \(t>0\) let \(Z=tX+Y\) and \(L_s=\ee^{-sH}\),
\(R_s=\ee^{-sK}\). Differentiating
\(\ee^{-st}L_s X R_s\) gives
\[
        AX+XB=\int_0^\infty\ee^{-st}L_s(AZ+ZB)R_s\,\dd s .
\]
For a scalar \(\lambda>0\), factor the middle term as
\[
 \begin{pmatrix} A/\sqrt\lambda & \sqrt\lambda I\end{pmatrix}
 \begin{pmatrix} Z&0\\0&Z\end{pmatrix}
 \begin{pmatrix}\sqrt\lambda I\\B/\sqrt\lambda\end{pmatrix}.
\]
Apply Cauchy--Schwarz to the two vector functions obtained by
testing the integral against unit vectors on each side. The
squared norms integrate to the quadratic forms of
\((H^{2\theta}+\lambda^2 I)(tI+2H)^{-1}/\lambda\) and the
same expression for \(K\). Hence
\[
        \|D_0\|\le(t+\|Y\|)\sup_{x\ge0}
               \frac{x^{2\theta}+\lambda^2}{\lambda(t+2x)}.
\]
Choose any \(b>0\), \(\lambda=b^\theta\) and
\(t=2(1-\theta)b/\theta\).
The tangent to \(x^{2\theta}\) at \(b\) bounds the supremum by
\(\theta b^{\theta-1}\). Taking \(b=\|Y\|/2\), or passing to
\(b\downarrow0\) if \(Y=0\), proves
\begin{equation}\label{eq:op}
                   \|D_0\|\le2^{1-\theta}\|Y\|^\theta .
\end{equation}
Scalar equality at \(A=B=X=1\) and
\(\ky{D_0}\le k\|D_0\|\) give \(C_{p,1}=1\) and \(C_{p,k}\le k\).
Example~\ref{ex:two} proves strict failure for \(k\ge2\) even with
\(Y>0\) in dimension two. Section~\ref{s:examples} gives the uniform
factor \(1.0314\). In the remaining estimates we may assume
\(Q_k>0\), since \(Y=0\) implies \(D_0=0\) by \eqref{eq:op}.

\subsection{A dimension-free estimate with a bounded remainder}
For \(s>0\) write \(P_s=\id_{(s,\infty)}(H)\). Apply
Theorem~\ref{t:main} to the map \(P_sX\) as a map into
the range of \(P_s\). The right side \(P_sY\) has
singular values at most \(y_j\). Thus
\begin{equation}\label{eq:layer}
 \ky{P_s X}\le
 \sum_{j\le k}\left(\frac{\log^+(y_j/s)}{2\pi}
                        +72\min(1,(y_j/s)^{1/4})\right).
\end{equation}
Using
\(H^\theta=\int_0^\infty\theta s^{\theta-1}P_s\,\dd s\) gives
\begin{equation}\label{eq:power}
       \ky{H^\theta X}\le
       \left(\frac{1}{2\pi\theta}+\frac{72}{1-4\theta}\right)Q_k,
                        \qquad 0<\theta<1/4 .
\end{equation}
Indeed the integrals of the two scalar functions with argument
\(y/s\), before their coefficients, are \(y^\theta/\theta\)
and \(y^\theta/(1-4\theta)\), respectively. The bound for
\(XK^\theta\) follows by taking adjoints. By \eqref{eq:polar},
for \(p\ge8\) we have
\begin{equation}\label{eq:cpupper}
             C_p\le 2^{1/p}\left(\frac p{2\pi}+
                                \frac{72}{1-4/p}\right)
                   =\frac p{2\pi}+O(1).
\end{equation}

We record a simpler bound for the remaining exponents and for
off-diagonal blocks used below.

\begin{lem}\label{l:block}
Let \(Z\) be a block of \(X\) between spectral subspaces of
\(K,H\), and let \(U_0\) be the corresponding block of \(Y\).
Use \(H_0,K_0\) for the two restricted coefficients. In either
of the following situations,
\[
 \textup{(i)}\quad sI\le H_0\le2sI,\quad K_0\ge0 ,
 \qquad
 \textup{(ii)}\quad H_0\ge sI,\quad 0\le K_0\le sI ,
\]
where \(s>0\), one has
\begin{equation}\label{eq:easy}
                 \ky{Z}\le2\sum_{j\le k}\min(1,y_j/s).
\end{equation}
The estimate also holds with the sides interchanged.
\end{lem}

\begin{proof}
In case (i) set \(b=3s/2\) and use
\[
        Z=U_0(K_0+bI)^{-1}+(bI-H_0)Z(K_0+bI)^{-1}.
\]
In case (ii) set \(b=s/2\) and use
\[
        Z=(H_0+bI)^{-1}U_0+(H_0+bI)^{-1}Z(bI-K_0).
\]
In each formula the second term has every Ky Fan norm at most
one third of that of \(Z\). The first term has norm at most
\(4/3\) because \(\|Z\|\le1\). Its \(j\)-th singular value is
also at most \(2y_j/(3s)\). Summing and absorbing the second
term proves the estimate. Taking adjoints interchanges the sides.
\end{proof}

Apply case (i) to the intervals \([s,2s)\) with
\(s=2^m,\ m\in\mathbb Z\). The contribution to \(\ky{H^\theta X}\)
is bounded by \((2s)^\theta\) times the right side of
\eqref{eq:easy}. For \(1/8\le\theta\le1/2\), summing the two
geometric series on either side of \(s=y_j\) gives an absolute
multiple of \(y_j^\theta\). The kernel of \(H\) contributes zero.
This proves \(C_p=O(1)\) for \(2\le p\le8\).

\subsection{Lower bounds from one grid}
Use \eqref{eq:cauchy} with \(b_j=\ee^{-jh}\), \(0\le j<k\),
and take \(X=T\), \(A=B=H^\theta\). The trace of \(AX+XB\)
and the single nonzero singular value \(2\sum_j b_j\) of \(Y\)
give
\begin{equation}\label{eq:lb}
 C_{p,k}\ge
 \frac{\sum_{j=0}^{k-1}\ee^{-jh/p}}
      {S_h^{1-1/p}(\sum_{j=0}^{k-1}\ee^{-jh})^{1/p}} .
\end{equation}
With \(h=1\) this proves \(C_{p,k}\gtrsim\min(k,p)\).
Letting \(k\to\infty\) and then \(h\downarrow0\) yields
\begin{equation}\label{eq:cplower}
                  C_p\ge\frac{p}{(2\pi)^{1-1/p}},
\end{equation}
since \(hS_h\to2\pi\) by Riemann sums.
Together with \eqref{eq:cpupper} this proves \eqref{eq:go}.

If \(k=o(p)\), choose \(h=\sqrt{p/k}\). Then \(h\to\infty\),
\(kh/p\to0\), and \(S_h\to1\), so \eqref{eq:lb} gives
\(C_{p,k}/k\to1\). If \(k/p\to\infty\), the same choice has
\(h\to0\) and \(kh/p\to\infty\). The numerator is asymptotic to
\(p/h\), and the two factors in the denominator have product
asymptotic to \(2\pi/h\). This yields the other limiting ratio.

\section{How the optimal sum depends on its length}\label{s:gamma}

We now prove \eqref{eq:profile}. The variable \(s\) in
\eqref{eq:G} corresponds to a logarithmic spectral distance divided
by \(p\). The density \(d(s)\) gives the number of singular values
per unit of unscaled logarithmic distance.

\begin{prop}\label{p:gamma}
For \(x>0\) there is a unique \(0<\lambda<1\) for which
\begin{equation}\label{eq:optimizer}
 d_\lambda(s)=
 \begin{cases}
       (F')^{-1}(\lambda\ee^s),&0\le s<\log(1/\lambda),\\
       0,&s\ge\log(1/\lambda)
 \end{cases}
 \qquad\text{satisfies}\qquad \int_0^\infty d_\lambda(s)\,\dd s=x.
\end{equation}
It is the unique maximizer in \eqref{eq:G} up to null sets.
The function \(\Gamma\) satisfies
\[
      \Gamma(x)\le\min(x,1/(2\pi)),\qquad
      \lim_{x\downarrow0}\Gamma(x)/x=1,\qquad
      \lim_{x\to\infty}\Gamma(x)=1/(2\pi).
\]
\end{prop}

\begin{proof}
By Lemma~\ref{l:curves}, \(F'\) decreases continuously from \(1\)
to \(0\). The integral in \eqref{eq:optimizer} is
\(\int_\lambda^1(F')^{-1}(v)\,\dd v/v\). It decreases continuously
from infinity to zero as \(\lambda\) increases from zero to one.
The maximum of \(\ee^{-s}F(z)-\lambda z\) over \(z\ge0\)
occurs uniquely at \(d_\lambda(s)\). Integration proves optimality
and uniqueness. The bounds follow from \(F(z)\le\min(z,1/(2\pi))\).
For both limits use the density \(\sqrt x\) on \([0,\sqrt x]\)
and zero elsewhere, giving
\(\Gamma(x)\ge(1-\ee^{-\sqrt x})F(\sqrt x)\).
\end{proof}

An alternative way to evaluate \(\Gamma\) uses only the parameter
\(c\) from \eqref{eq:x}. For \(c_0\in(0,1)\) put
\(\lambda=u(c_0)\). Substituting \(u(c)=\lambda\ee^s\) in
\eqref{eq:optimizer} and \eqref{eq:G} yields
\begin{equation}\label{eq:param}
 x=\int_{c_0}^1\frac{c\K(c')}{2\pi u(c)}\,\dd c,\qquad
 \Gamma(x)=\frac{u(c_0)}{4}\int_{c_0}^1\frac{c}{u(c)^2}\,\dd c.
\end{equation}

In fact the second integral has a simpler evaluation. For
\(0\le s<\log(1/\lambda)\), set \(d=d_\lambda(s)\), so
\(\ee^{-s}F'(d)=\lambda\). Integrating
\[
          \frac{\dd}{\dd s}\{\ee^{-s}F(d)-\lambda d\}
                                      =-\ee^{-s}F(d)
\]
and using \(d\to0\) at the upper endpoint gives
\begin{equation}\label{eq:short}
       \Gamma(x)=F(d_\lambda(0))-\lambda d_\lambda(0)
                =v(c_0)=\frac{u(\sqrt{1-c_0^2})}{2\pi}.
\end{equation}
The values below, rounded to six decimals, illustrate the two
different optimization problems. For example, the row
\(c_0^2=1/2\) describes the leading coefficient of \(C_{p,k}/p\)
when \(k/p\) tends to approximately \(0.105761\). The formulas
\eqref{eq:param} and \eqref{eq:short} provide independent
numerical evaluations of the last column.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(c_0^2\)& \(\lambda\)& \(x\)& \(F(x)\)& \(\Gamma(x)\)\\
\midrule
\(0.98\)&0.961512&0.002559&0.002559&0.002506\\
\(0.80\)&0.727049&0.030441&0.030441&0.025677\\
\(0.50\)&0.423607&0.105761&0.102116&0.067419\\
\(0.20\)&0.161336&0.287889&0.157010&0.115713\\
\(0.05\)&0.039520&0.645311&0.159153&0.145636\\
\(0.005\)&0.003929&1.453216&0.159155&0.157350\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Upper bound by spectral intervals}
Let \(p\ge8\), \(\ell=\sqrt p\), \(\delta=\ell/p\), and write
\[
   I_m=[a_m,b_m)=[\ee^{m\ell},\ee^{(m+1)\ell}),\qquad m\in\mathbb Z .
\]
Retain the normalization \(\|X\|=1\) and notation \eqref{eq:q}.
For \(y>0\), summing on the two sides of \(a_m=y\) gives
\begin{equation}\label{eq:cost}
 \sum_{m\in\mathbb Z}b_m^\theta\min(1,(y/a_m)^{1/4})
                         \le C_0 y^\theta/\delta
\end{equation}
with an absolute constant \(C_0\). Indeed the ratios away from
the splitting point are \(\ee^{-\delta}\) and
\(\ee^{-(1/4-\theta)\ell}\), and \(1/4-\theta\ge1/8\).
The same estimate holds at \(y=0\).

For \(H\) in \(I_m\), split the columns according as \(K<a_m\),
\(K\) lies in \(I_m\), or \(K\ge b_m\), in spectral notation.
Apply Lemma~\ref{l:block}(ii) at \(a_m\) to the first block,
and at \(b_m\) after taking adjoints to the third. Multiplication
by \(H^\theta\) costs at most \(b_m^\theta\).
By \eqref{eq:cost}, the total Ky Fan norm of the contributions
from all these outer blocks is \(O(Q_k/\delta)\). Rows on which
\(H=0\) have zero weight. Columns on which \(K=0\) were
included in the first block.

The middle blocks form a direct sum. Allocate \(k_m\) of the
leading singular values to its \(m\)-th block, with
\(\sum k_m\le k\), and set
\[
                r_m=\#\{j\le k:y_j\ge a_m\}.
\]
The corresponding block of \(Y\) has norm at most \(2b_m\)
by its defining equation, and its \(j\)-th singular value is
at most \(y_j\). The quantity \(L\) in Theorem~\ref{t:main} for
that block is thus at most \(r_m(\ell+\log 2)\).
Use \eqref{eq:individual}, then the Lipschitz bound in
\eqref{eq:inf} to remove \(\log 2\). The total cost of that
removal and of the \(72R\) terms is \(O(Q_k/\delta)\) by
\eqref{eq:cost}. We obtain
\begin{equation}\label{eq:sum}
 \ky{H^\theta X}\le
      \sum_{m:r_m>0} b_m^\theta\ell r_m
             F\left(\frac{k_m}{\ell r_m}\right)+O(Q_k/\delta).
\end{equation}
Here \(k_m\) can be chosen by sorting the singular values
\emph{after} multiplication by \(H^\theta\).

Distribute each summand equally among the \(j\le k\) with
\(y_j\ge a_m\). For fixed \(j\) with \(y_j>0\) these are the
intervals \(m\le M_j=\lfloor\log(y_j)/\ell\rfloor\).
On \([(M_j-m)\delta,(M_j-m+1)\delta)\) set
\(d(s)=k_m/(\ell r_m)\). This density has integral at most
\(k/p\), and \(b_m^\theta\le y_j^\theta\ee^{2\delta-s}\)
there. Thus the share assigned to \(j\) is at most
\(y_j^\theta p\ee^{2\delta}\Gamma(k/p)\).
Summing over \(j\) and using Proposition~\ref{p:gamma} gives
\[
       \ky{H^\theta X}\le
          \big(p\Gamma(k/p)+O(\sqrt p)\big) Q_k .
\]
Apply the same argument to the adjoint equation and use
\eqref{eq:polar}. Since \(2^\theta=1+O(1/p)\), this proves the
upper estimate in \eqref{eq:profile} for \(p\ge8\).
The bounded range \(2\le p\le8\) follows from \eqref{eq:go}.

\subsection{A uniform lower error from lattice tails}
We now prove the lower estimate in \eqref{eq:profile}. We partition
the support of the rescaled optimal density into intervals of mass one.
The resulting grid has increasing spacings. To make the matrix a
contraction we adjust the weight at each node. A bound on the total
variation of the tails controls the total weight lost in this adjustment.

Let $\kappa(t)=\sech(t/2)$, $w(h)=1/S_h$ and $a(h)=w(h)/h=F(1/h)$.
Then $w$ increases to one and $a$ decreases from $1/(2\pi)$ to zero.
For $x\ge0$ set
\[
 U_h(x)=h\sum_{n\ge1}\kappa(x+nh),\qquad R_h(x)=a(h)U_h(x).
\]
In particular $R_h(0)=(1-w(h))/2$. We claim that
\begin{align*}
 |\partial_h R_h(x)|&\le \ee^{-x/2}g(h),\\
 \int_0^\infty g(h)\,dh&\le G=
 \frac{10+2/(\ee^{1/2}-1)-8\log(1-\ee^{-1/2})}{2\pi}.
\end{align*}
Indeed, $U_h(x)\le\int_0^\infty \kappa(x+y)\,dy\le4\ee^{-x/2}$.
Termwise differentiation on compact subintervals of $h>0$ gives
$\partial_hU_h(x)=\sum_{n\ge1} b(nh)$ with
$b(y)=\kappa(x+y)+y\kappa'(x+y)$. Since $\int_0^\infty b(y)\,dy=0$,
we can subtract on each interval $[(n-1)h,nh]$ its average from
the endpoint value. The absolute value of the difference is bounded
by the integral of $|b'|$ on that interval. Thus
\[
 |\partial_hU_h(x)|\le\int_0^\infty |b'(y)|\,dy
 \le \ee^{-x/2}\int_0^\infty (2+y/2)\ee^{-y/2}\,dy=6\ee^{-x/2}.
\]
Here $|\kappa'(t)|\le\ee^{-t/2}$ and $|\kappa''(t)|\le\ee^{-t/2}/2$ for $t\ge0$.
Direct summation also bounds the derivative by
$\ee^{-x/2}\sum_{n\ge1}(2+nh)\ee^{-nh/2}$. We can take
\[
 g(h)=-4a'(h)+\frac{1}{2\pi}
 \begin{cases}
 6,&0<h\le1,\\
 \sum_{n\ge1}(2+nh)\ee^{-nh/2},&h>1.
 \end{cases}
\]
Integrate the series using
$\int_1^\infty(2+nh)\ee^{-nh/2}\,dh=(2+8/n)\ee^{-n/2}$
to obtain the claimed variation bound.

\subsection{An increasing mesh}
Let $0=z_0<z_1<\dots<z_k$ have nondecreasing steps $h_i=z_{i+1}-z_i$.
Use the $k$ left endpoints as nodes. For $0\le i<k$ put $w_i=w(h_i)$,
$R_i=R_{h_i}$ and $r_i=\sum_{j<k}w_j\kappa(z_i-z_j)$.
Write $\Delta_j=w_j-w_{j-1}$ and $D_j=\int_{h_{j-1}}^{h_j}g(h)\,dh$
for $1\le j<k$. Then $\sum D_j\le G$ and $\sum\Delta_j\le1$.

\smallskip
\noindent The identity $R_j(x)-R_j(x+h_j)=w_j\kappa(x+h_j)$
telescopes on both sides of a node. On the right, first split
$w_j=w_{j-1}+\Delta_j$. We obtain
\begin{align*}
 \sum_{j<i}w_j\kappa(z_i-z_j)
 &=R_i(0)-R_0(z_i-z_0)+\sum_{j=1}^i(R_{j-1}-R_j)(z_i-z_j),\\
 \sum_{j>i}w_j\kappa(z_j-z_i)
 &=R_i(0)-R_{k-1}(z_{k-1}-z_i)\\
 &\quad+\sum_{j>i}(R_j-R_{j-1})(z_j-z_i)
        +\sum_{j>i}\Delta_j\kappa(z_j-z_i).
\end{align*}
Drop the nonpositive boundary terms, use $w_i+2R_i(0)=1$ and apply
the variation bound. This gives
\[
 (r_i-1)_+\le\sum_{j=1}^{k-1}D_j\ee^{-|z_i-z_j|/2}
                +\sum_{j>i}\Delta_j\kappa(z_j-z_i).
\]
For fixed $j$, compare each term on the left of $z_j$ to the
integral on the following interval, using $w_i\le h_i/(2\pi)$. Then
\[
 \sum_{i<j} w_i\ee^{-(z_j-z_i)/2}\le1/\pi,\qquad
 \sum_{i<j} w_i\kappa(z_j-z_i)\le1/2 .
\]
On the right, split $w_i=w_{i-1}+\Delta_i$ for $i>j$ and compare
the first part with the integral on the preceding interval. Thus
$\sum_{i\ge j}w_i\ee^{-(z_i-z_j)/2}\le w_j+1/\pi+
\sum_{i>j}\Delta_i\le1+1/\pi$. Consequently
\[
 \sum_i w_i(r_i-1)_+\le(1+2/\pi)G+1/2<6 .
\]

For the strict numerical bound, $\pi>157/50$ and the fourth Taylor
polynomial gives $\ee^{1/2}>211/128$. Since $\ee>8/3>211/83$,
we obtain $-\log(1-\ee^{-1/2})<1$. Substitution gives
$(1+2/\pi)G+1/2<24533367/4091734<6$.

\subsection{Quantiles of the optimizer}
Choose $d=d_\lambda$ from Proposition~\ref{p:gamma} at $x=k/p$. It decreases to
zero on its support. Set $z_k=p\log(1/\lambda)$ and choose all
subintervals with $\int_{z_i}^{z_{i+1}}d(z/p)\,dz=1$. The total mass
is $k$, and the steps are nondecreasing. Concavity and the left endpoint
weight give
\[
 p\Gamma(k/p)\le\sum_i\ee^{-z_i/p} h_i F(1/h_i)
               =\sum_i\ee^{-z_i/p}w_i .
\]
Put $M_i=\max(1,r_i)$, $u_i=w_i/M_i$ and
$X_{ij}=\sqrt{u_i u_j}\kappa(z_i-z_j)$. Then $\sum_i(w_i-u_i)<6$.
Indeed, $w_i-u_i\le w_i(r_i-1)_+$ term by term.
The Gram representation \eqref{eq:cauchy} gives $X>0$. Testing against
$v_i=\sqrt{w_iM_i}$ gives $(Xv)_i=\sqrt{u_i}r_i\le v_i$. Thus $\|X\|\le1$ by the Schur test.
For $H=K=\operatorname{diag}(\ee^{-z_i})$ and $A=B=H^{1/p}$,
$Y=2ff^*$ where $f_i=\ee^{-z_i/2}\sqrt{u_i}$. Hence $\|Y\|\le2$
by $Y=HX+XH$. Since $Y$ has rank one,
$2^{1-\theta}\|X\|^{1-\theta}\sum_{j\le k}s_j(Y)^\theta\le2$.
The matrix $D_0$ has order $k$ and the trace
of $AX+XB$ equals $2\sum_i\ee^{-z_i/p}u_i$. Thus \eqref{eq:C} and the trace lower bound give
\[
 \boxed{C_{p,k}\ge\sum_i\ee^{-z_i/p}u_i\ge p\Gamma(k/p)-6.}
\]
This completes the proof of Theorem~\ref{t:means} for matrices.

\section{Operator limits and further questions}\label{s:final}

For a bounded operator \(Z\) on Hilbert spaces set
\(s_j(Z)=\inf_{\rank W<j}\|Z-W\|\). Each \(s_j\) is
\(1\)-Lipschitz in operator norm. The sum \(\ky Z\) is the
supremum of
\(\big|\sum_{j=1}^k\langle Z f_j,g_j\rangle\big|\)
over orthonormal frames in the domain and codomain, after zero
padding when necessary. This follows from the spectral theorem
applied to \(|Z|\) and polar decomposition, or from the usual
Ky Fan variational principle.

For \eqref{eq:individual}, approximate \(H,K\) in norm by
finite-spectrum operators with \(H\ge aI,\ K\ge0\) preserved.
For \eqref{eq:C}, approximate the normal \(A,B\) by normal
finite-spectrum operators. Their absolute powers converge in
norm. For a pair of finite spectra and any fixed frames, take on
each side the span of the spectral projections of the corresponding
frame vectors. These finite-dimensional spaces contain the frames
and reduce the two coefficients on their respective sides.
Compress \(X\) between them. Both sides of the Sylvester equation,
and also \(AX+XB\) in the second problem, compress exactly.
The norm of \(X\) and each \(s_j(Y)\) can only decrease.
These comparisons use the right side of each finite-spectrum
equation. Those right sides converge in norm to the original \(Y\). Take
the supremum over the frames, then pass to the norm limit for
each fixed \(k\). For the rank bound in \eqref{eq:sharp}, apply
\eqref{eq:individual} to the original operators after passing to
the limit. No rank preservation is needed during spectral
approximation. The finite-dimensional examples give all the
corresponding lower bounds.

The proof leaves open the exact values of \(C_{p,k}\) for
\(k\ge2\) at fixed \(p\). Two quantitative questions arise
already in the limits studied here. Does
\(C_p-p/(2\pi)\) converge? Does the difference
\(C_{p,k}-p\Gamma(k/p)\) admit an absolute upper bound?
The increasing mesh bounds it below by \(-6\).
In the upper estimate of \eqref{eq:profile}, a logarithmic interval length
\(\ell\) costs \(O(\ell)\) in variation of the weight and
\(O(p/\ell)\) at the interval boundaries.

\subsection*{Reproducibility}
The ancillary directory contains thirteen verification programs,
their logs and instructions for running them with Python.
The checks cover the finite counterexamples, compression and counting
identities, potential and elliptic formulas, spectral blocks and grid
normalization. The proofs above are analytic.

\section*{Contributions and AI assistance}
Rui Hao directed the research on Sylvester equations and means inequalities for normal operators and selected the problems studied here.

ChatGPT and Codex assisted with the mathematical arguments, examples, literature review, verification programs, numerical checks and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\noindent This version is distributed under HEX NOAI 1.0.

\end{document}